\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\ZF}{\mathrm{ZF}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Fix}{\operatorname{Fix}}

\title[Frobenius factorization and the Murty--Patankar conjecture]
{Frobenius factorization and the Murty--Patankar conjecture}
\author{Sihan Chen}
\date{December 1, 2026}
\hypersetup{
  pdftitle={Frobenius factorization and the Murty--Patankar conjecture},
  pdfauthor={Sihan Chen}
}

\begin{document}

\begin{abstract}
Assume that the Dedekind zeta functions of all number fields
have a common zero-free half-plane \(\Re s>1-\delta\) for some
\(\delta>0\), as asserted for \(\delta=1/32\) by Cureton and
Thorner. We prove the Murty--Patankar conjecture after a
finite base extension. More precisely,
let \(A\) be an absolutely simple abelian variety over a number
field with connected \(\ell\)-adic monodromy groups. Write
\(D=\End^0(A_{\overline K})\), \(E=Z(D)\), and \(m^2=[D:E]\).
At a density-one set of good places \(v\), the reduction \(A_v\) is
isogenous to the \(m\)-th power of an absolutely simple abelian variety.
Thus simple reduction has density one precisely when \(D\) is
commutative. For each fixed number field \(L\), on a density-one
set the distinct irreducible factors of the Frobenius polynomial
over \(L\) are indexed by the field factors of \(E\otimes_{\Q}L\).
We determine their degrees and give a power-saving bound for
the exceptional places in the absolutely simple case. We
also obtain Zywina's decomposition for arbitrary abelian
varieties from the same analytic input. The proof compares
root counts modulo auxiliary primes with their second moment
over places of reduction.
\end{abstract}

\maketitle

\noindent
Time constraints limited the breadth and depth of the literature
search. Readers who identify substantial overlap with a manuscript
of their own that was already publicly available are invited to
contact the author at
\href{mailto:3565586261@qq.com}{\nolinkurl{3565586261@qq.com}}.

\section{Introduction}

Let \(A\) be an abelian variety over a number field \(K\).
At a finite place \(v\) of good reduction, let \(A_v\) denote its
reduction over the residue field \(\kappa(v)\). Write \(P_v(t)\)
for the monic characteristic polynomial of arithmetic Frobenius
on its rational Tate module at any prime different from the residue
characteristic. If \(A\) is absolutely simple, its reduction can
still decompose up to isogeny. Murty and Patankar
\cite[Conjecture~5.1]{MP} conjectured that simple reduction has
density one if and only if the geometric endomorphism algebra
is commutative.
They established cases including CM varieties and abelian varieties
attached to weight-two modular forms \cite[Theorems~3.1 and~4.1]{MP}.
In Zywina's formulation \cite[Conjecture~1.1]{Zywina}, one allows a
finite extension of \(K\). This qualification is needed. For example,
the Jacobian of \(y^2=x^5-1\) over \(\Q\) has commutative geometric
endomorphism algebra and splits at the good primes
\(p\equiv -1\pmod 5\), as explained in \cite[Section~1]{Zywina}.

Achter established the density-one absolute simplicity conclusion
for several classes, including totally real multiplication in odd
relative dimension and certain totally imaginary actions
\cite[Theorem~A]{Achter09}, and gave quantitative estimates
\cite{Achter12}. Thakur obtained the conclusion for weakly
Mumford-type varieties \cite[Theorem~1.1]{Thakur}. In the other
direction, Zywina proved a density-one splitting result. Florit
showed that a simple abelian variety with noncommutative endomorphism
algebra over its field of definition splits at all but finitely
many places \cite{Florit}.

Zywina \cite[Theorems~1.2 and~1.4]{Zywina} identifies the expected
multiplicities from the endomorphism algebra. After passing to the
connectedness field, his theorem gives \(A_v\sim B_v^m\) at
almost all places for absolutely simple \(A\). He establishes the
absolute simplicity of \(B_v\) and the analogous product formula
under the Mumford--Tate conjecture.
Hui \cite[Theorem~1.4 and Remark~1.5]{Hui} proved unconditionally
that the Frobenius polynomial is generically the \(m\)-th power
of a separable polynomial. The remaining issue is the irreducibility
of that polynomial over \(\Q\). Here we prove this irreducibility
in every dimension from an analytic input.

For \(0<\delta\leq \tfrac12\), let \(\ZF(\delta)\) be the
assertion that every number field \(M\) satisfies
\[
  \zeta_M(s)\ne 0 \qquad (\Re s>1-\delta,\ s\ne 1).
\]
Theorem~1.1 of Cureton and Thorner \cite{CT}, version~2, asserts
\(\ZF(1/32)\). Its accompanying Lean repository contains a
formalization of this assertion. The Palomar entry linked in
\cite{CT} records a replay of the Dedekind zeta statement.
Tang \cite[Remark~1.3]{Tang} reports a review of the written
proof and supplementary arguments. The results below state
\(\ZF(\delta)\) explicitly and use the prime-counting theorem
of Frei, Sofos, and Widmer \cite[Theorem~1.1]{FSW} to apply it.

\begin{theorem}\label{thm:main}
Let \(A/K\) be an absolutely simple abelian variety of dimension \(g>0\)
with connected \(\ell\)-adic algebraic monodromy groups. Set
\[
 d=2g,\qquad D=\End^0(A_{\overline K}),\qquad
 E=Z(D),\qquad m^2=[D:E].
\]
At every good place \(v\) the Frobenius polynomial \(P_v\) has the
form \(R_v^m\) for a unique monic polynomial \(R_v\in\Z[t]\).

Assume \(\ZF(\delta)\), and fix a number field \(L\). Write
\(E\otimes_{\Q}L=\prod_{j=1}^s L_j\) as a product of fields.
Apart from \(O_{A,K,L,\delta}(X^{1-\epsilon})\) good places of
norm at most \(X\), where \(\epsilon=\delta/(8(d^2+1))\), the
following hold.
\begin{enumerate}
\item \(R_v\) is irreducible over \(\Q\), and no quotient of two
distinct roots is a root of unity.
\item The isogeny \(A_v\sim_{\kappa(v)} B_v^m\) holds for an
absolutely simple \(B_v/\kappa(v)\) of dimension \(g/m\).
\item Over \(L\) the polynomial \(R_v\) has \(s\) irreducible factors,
with degrees, counted as a multiset,
\[
       \left\{\frac{2g}{m[E:\Q]}\,[L_j:L]\ \middle|\ 1\le j\le s\right\}.
\]
\end{enumerate}
\end{theorem}

\begin{corollary}[Murty--Patankar]\label{cor:mp}
Assume \(\ZF(\delta)\). Let \(A\) be absolutely simple over a
number field, and pass to its connectedness field. The set of
places of absolutely simple reduction has natural density one
if the geometric endomorphism algebra is commutative and
natural density zero if it is noncommutative. The same density
statement holds for simplicity over the residue field.
\end{corollary}

\begin{theorem}[Product decomposition]\label{thm:product}
Assume \(\ZF(\delta)\). Let \(A/K\) have connected algebraic
monodromy groups, and write \(A\sim_K\prod_{i=1}^r A_i^{n_i}\)
with the \(A_i\) absolutely simple and pairwise geometrically
nonisogenous. Such a decomposition exists. Put
\[
 D_i=\End^0((A_i)_{\overline K}),\qquad m_i^2=[D_i:Z(D_i)].
\]
At a set of places \(v\) of natural density one, there is an
isogeny over the residue field
\[
        A_v\sim_{\kappa(v)}\prod_{i=1}^r B_{i,v}^{\,n_i m_i},
        \qquad \dim B_{i,v}=\frac{\dim A_i}{m_i},
\]
where the \(B_{i,v}\) are absolutely simple and pairwise
geometrically nonisogenous.
\end{theorem}

\subsection{Relation to previous work}

Zywina \cite[Theorem~1.5 and Lemma~6.7]{Zywina} obtains
relative Frobenius factorizations from the generic Weyl-group
action under the Mumford--Tate conjecture. Costa, Lombardo,
and Voight \cite[Propositions~3.8 and~3.9]{CLV} describe the
corresponding normic factors and their coefficient fields.
Over a sufficiently large fixed normal extension of \(L\),
these results index the irreducible factors by embeddings of
\(E\). The orbits of the Galois group over \(L\) then give the
degrees in Theorem~\ref{thm:main}(3). Zywina also gives a
power saving for the failure of absolute simplicity under
Mumford--Tate, GRH, and independence of the representations
\cite[Theorem~9.2]{Zywina}. For surfaces, Wang obtains
stronger exponents under GRH \cite{Wang}.

At a fixed \(v\), the average number of
\(\F_\ell\)-roots of the squarefree Frobenius polynomial over
auxiliary primes \(\ell\) measures its number of irreducible
factors. This is the one-variable case of the point-counting
principle in Shao \cite[Theorem~2.2]{Shao}. Baldwin and Sivek
\cite[Proposition~4.1]{BaldwinSivek} use a uniform zero-free
half-plane to estimate root counts for a fixed polynomial.
At a fixed \(\ell\), we compute the mean of the same statistic
on the image of Galois on \(A[\ell]\), using the action on
maximal tori. Such torus counts and independence of the
auxiliary primes are also used in
\cite[Lemma~5.1 and Section~6]{Zywina} and
\cite[Sections~3--4]{BHL}.

The argument uses these two averages at the same scales.
Faltings' commutant theorem identifies the Weyl orbits at each
\(\ell\) with the embeddings of \(E\). The mean on every relevant
image coset therefore depends only on the splitting of \(\ell\)
in \(E\). A second moment over \(v\) gives concentration around
this mean after averaging in \(\ell\). Because the factor count
is an integer, a uniform approximation of error less than
one half gives the exact count. The calculation treats each
\(\ell\)-adic group separately and combines the resulting
means through their common orbit labels in \(E\).

\section{Monodromy and the weight partition}\label{sec:weights}

For the proof of Theorem~\ref{thm:main}, let \(A\) have the
hypotheses of that theorem. Put \(V_\ell=V_\ell(A)\), let
\(\rho_\ell:\Gal(\overline K/K)\to\operatorname{GL}(V_\ell)\)
be the Tate-module representation, and let \(G_\ell\) be its
Zariski closure. Write \(\mathcal G_\ell\) for the schematic
closure on the Tate lattice \(T_\ell(A)\).
At all sufficiently large \(\ell\), \(\mathcal G_\ell\) is
reductive by \cite[Proposition~2.10]{Zywina}. We denote its
special fiber by \(\overline G_\ell\) and the representation
on \(A[\ell]\) by \(\overline\rho_\ell\).

For a number field \(F\) and a rational prime \(\ell\)
unramified in \(F\), let \(r_\ell(F)\) be the number of primes
of \(F\) above \(\ell\) with residue degree one. Equivalently,
it is the number of embeddings of \(F\) into \(\overline\Q\)
fixed by an arithmetic Frobenius in a normal closure.

\begin{lemma}\label{lem:weights}
Let \(T\) be a maximal torus of \(G_\ell\) over
\(\overline{\Q}_\ell\), and let \(\Omega\) be the set of
distinct weights of \(V_\ell\) for \(T\). Each weight has
multiplicity \(m\). The Weyl orbits of \(\Omega\) are indexed
by the embeddings of \(E\) into \(\overline{\Q}_\ell\).
For a torus defined over \(\Q_\ell\) the indexing is
Galois equivariant.

For all sufficiently large \(\ell\), the special fiber
\(\overline G_\ell\) has the same weight and orbit description.
For a rational maximal torus of \(\overline G_\ell\), arithmetic
Frobenius fixes \(r_\ell(E)\) of its Weyl orbits. The
character lattices with the weight sets can be identified
over algebraic closures with one fixed lattice and weight set.
\end{lemma}

\begin{proof}
Over a finite extension of \(K\) all geometric endomorphisms
are defined. Restriction to a finite-index subgroup leaves
the connected Zariski closure unchanged. Faltings' theorem
\cite{Faltings} then gives
\[
     \End_{G_\ell}(V_\ell)=D\otimes_{\Q}\Q_\ell .
\]
It also follows that the geometric endomorphisms are already
defined over \(K\). Since \(D\) is a division algebra with
center \(E\) and degree \(m\) over its center,
\[
     D\otimes_{\Q}\overline{\Q}_\ell
     \cong\prod_{\tau:E\hookrightarrow\overline{\Q}_\ell}
                  \operatorname{Mat}_m(\overline{\Q}_\ell).
\]
By semisimplicity, the central idempotents on the right
cut out the isotypic summands of \(V_\ell\) over
\(\overline{\Q}_\ell\). Each comes from an irreducible module
occurring \(m\) times. Pink's theorem on weak Mumford--Tate
pairs gives minuscule irreducible constituents
\cite[Theorem~5.10 and Corollary~5.11]{Pink}. For the application
to Tate modules, see \cite[Proposition~2.11 and Lemma~7.1]{Hui}.
In each irreducible module the weights are a single Weyl
orbit, with multiplicity one. The weight sets of distinct
irreducible modules are disjoint. Indeed, a common weight
would give the same orbit, hence the same highest weight
with respect to a common Borel subgroup. The irreducible
modules would then be isomorphic. This identifies the
orbits with the idempotent labels. Galois permutes the
idempotents as it permutes the embeddings of \(E\).

For the integral comparison, discard the primes that ramify
in \(E\), divide the index of the center's integral order
in \(\mathcal O_E\), or where \(\mathcal G_\ell\) fails to be
reductive. A rational maximal torus in the special fiber
lifts to a maximal torus over \(\Z_\ell\) by smoothness of
the scheme of maximal tori and Hensel's lemma
\cite[Theorem~3.2.6]{Conrad}. After an unramified extension
this torus splits. Its weight submodules on the Tate lattice
are direct summands, so reduction preserves their ranks.
The action of \(\mathcal O_E\otimes\Z_\ell\) on the Tate
lattice commutes with the group scheme, since commutation
holds on the generic fiber and the scheme is flat.
Over an unramified extension this finite \'{e}tale algebra
splits into its primitive idempotents, and those idempotents
specialize with their Frobenius action. The Weyl action also
specializes, by the root datum of the reductive group scheme.
Thus the fixed orbits are counted by \(r_\ell(E)\).

Finally, Serre's maximal Frobenius torus theorem
\cite[Proposition~2.4]{Zywina} gives a good place \(v_*\) for
which the group generated by the eigenvalues of Frobenius is
free abelian of the common rank of the monodromy groups.
For every \(\ell\) away from the residue characteristic of
\(v_*\), evaluation at this Frobenius identifies the character
lattice of its maximal torus with the group generated by
these eigenvalues. In fact evaluation is onto since the
weights generate the lattice by faithfulness. It is an
isomorphism since the source and target are free of the
same rank. Evaluation sends the weight set to the set of
distinct eigenvalues. This gives the required fixed lattice
and weight set, also for the large-\(\ell\) special fibers.
\end{proof}

\begin{corollary}\label{cor:power}
For every good place \(v\), the characteristic polynomial
\(P_v\) is the \(m\)-th power of a monic polynomial in \(\Z[t]\).
\end{corollary}

\begin{proof}
Choose \(\ell\) away from the residue characteristic of \(v\).
The semisimple part of \(\rho_\ell(\Frob_v)\) belongs to a
maximal torus of \(G_\ell\) over \(\overline{\Q}_\ell\).
Lemma~\ref{lem:weights} shows that every eigenvalue has
multiplicity a multiple of \(m\), even when different weights
evaluate to the same value. The monic \(m\)-th root of \(P_v\)
has algebraic integer coefficients because its roots are
algebraic integers. It is unique and hence its coefficients
are fixed by \(\Gal(\overline\Q/\Q)\). These coefficients
belong to \(\Z\).
\end{proof}

\section{Root counts on residual image cosets}\label{sec:finite}

In this section \(\ell\) is sufficiently large, \(q=\ell\),
and \(G=\overline G_\ell\) over \(\F_q\). Let
\(I\subseteq G(\F_q)\) be the image of the \(\F_q\)-points
of the simply connected cover of \(G^{\rm der}\).
For \(h\in G(\F_q)\), let \(x_\ell(h)\) be the number of
distinct eigenvalues on \(A[\ell]\) that lie in \(\F_q\).

\begin{lemma}\label{lem:local}
Suppose \(J\subseteq G(\F_q)\) contains \(I\) and has index
bounded independently of \(\ell\). On every coset \(uJ\),
with the uniform measure, one has
\begin{equation}\label{eq:local-mean}
       \E_{uJ}\,x_\ell=r_\ell(E)+O(\ell^{-1}).
\end{equation}
For every fixed integer \(b\ge1\), the proportion in that coset
of elements \(h\) for which \(h^b\) has fewer than \(d/m\)
distinct eigenvalues over \(\overline{\F}_q\) is
\(O_b(\ell^{-1})\). The constants in both estimates may depend
on \(A,K\) and the index bound and are uniform in the coset.
\end{lemma}

\begin{proof}
We first check that a rational maximal torus \(T'\subseteq G\)
maps onto \(G(\F_q)/I\). The subgroup \(I\) is normal because
conjugation on \(G^{\rm der}\) lifts to the simply connected
cover. The map \(T'\to G/G^{\rm der}\) is surjective, with
kernel the maximal torus \(T'\cap G^{\rm der}\) of \(G^{\rm der}\).
Lang's theorem gives surjectivity on rational points.
Let \(Z\) denote the kernel of the simply connected cover of
\(G^{\rm der}\). The cokernel on rational points of that
cover is \(H^1(\F_q,Z)\), by Lang's theorem for the cover.
The preimage of \(T'\cap G^{\rm der}\) is itself a torus, so
Lang's theorem gives a surjection from \((T'\cap
G^{\rm der})(\F_q)\) to the same \(H^1(\F_q,Z)\).
One can use flat cohomology in these exact sequences.
Consequently every coset modulo \(I\) has a representative
in \(T'(\F_q)\), and \(G(\F_q)/I\) is abelian. In particular,
\begin{equation}\label{eq:coset-torus}
          |T'(\F_q)\cap uJ|
          =\frac{|T'(\F_q)|}{[G(\F_q):J]} .
\end{equation}

Choose one rational maximal torus \(T_0\) and let \(\sigma\)
be arithmetic Frobenius on its character lattice and on its
Weyl group \(W\). The types of rational maximal tori are the
\(W\)-conjugacy classes in \(W\sigma\). In a torus of type
\(w\sigma\) the arithmetic action on its weights is \(w\sigma\).
For each type the number of tori is
\begin{equation}\label{eq:number-tori}
        \frac{|G(\F_q)|}{|T'(\F_q)|\,|C_W(w\sigma)|},
\end{equation}
where \(C_W(w\sigma)\) is the stabilizer in \(W\) under
conjugation. Recall the argument. Writing \(T'=gT_0g^{-1}\)
over \(\overline{\F}_q\), rationality says that
\(g^{-1}\Frob_q(g)\) is in the normalizer of \(T_0\).
Its image in \(W\) gives the type, up to twisted conjugation.
Lang's theorem for \(G\) realizes every type, and Lang's
theorem for the torus shows that tori of the same type are
\(G(\F_q)\)-conjugate. The rational normalizer modulo
\(T'(\F_q)\) is \(C_W(w\sigma)\), again by Lang's theorem.
This gives \eqref{eq:number-tori}. See also \cite[Section~3.1]{BHL}.

Fix \(b\). In each rational torus discard the points where
two distinct weights have the same value after taking their
\(b\)-th powers. The proportion discarded is \(O_b(q^{-1})\)
in the torus and in its intersection with any coset \(uJ\).
For the uniform estimate, use the fixed lattice \(\Lambda\)
and weight set of Lemma~\ref{lem:weights}. The group of lattice
automorphisms permuting the weight set is finite because
the weights generate \(\Lambda\). Choose a norm on
\(\Lambda\otimes_\Z\mathbb R\) invariant under this finite group.
The Lang isogeny on \(T'\) has kernel \(T'(\F_q)\) and
pulls characters back by \(q\gamma-1\), where \(\gamma\) is
the finite-order action on characters induced by the torus
(or its inverse, depending on the convention for Frobenius).
Thus the character group of \(T'(\F_q)\) is
\(\Lambda/(q\gamma-1)\Lambda\).
For \(\chi=b(\lambda-\lambda')\ne0\), let \(n_\chi\) be the
order of its image in this quotient. There is a nonzero
\(a\in\Lambda\) with \(n_\chi\chi=(q\gamma-1)a\). Thus
\[
          n_\chi\|\chi\|\ \geq\ (q-1)\|a\|\ \gg q .
\]
The characters considered form a fixed finite set, so
the kernel proportion \(1/n_\chi\) is \(O_b(q^{-1})\).
A union bound and \eqref{eq:coset-torus} give the stated
estimate in every coset.

Each retained element \(t\) belongs to a unique maximal torus.
To see this, every root in the characteristic-zero root datum
is a difference of two weights: a nonzero root operator acts
nontrivially on the faithful representation and sends one weight
space to another. The differences persist in the specialized
root datum. Distinct weights take distinct values on a retained
element, so no root takes value one there. The identity component
of the centralizer of \(t\) is its torus. Any maximal torus
containing \(t\) is contained in that identity component,
which proves uniqueness.

By \eqref{eq:coset-torus} and \eqref{eq:number-tori}, the
proportion of retained points of type \(w\sigma\) in \(uJ\) is
\[
          \frac{1}{|C_W(w\sigma)|}+O_b(q^{-1}).
\]
The main terms sum to one over the types by the class formula
on the coset \(W\sigma\). The number of types is uniformly
bounded, since \(W\) acts faithfully on the fixed weight set.
Thus the complement of the retained points has proportion
\(O_b(q^{-1})\), proving the assertion about \(h^b\).

Use \(b=1\) to compute the mean. For \(t\) of type \(w\sigma\)
in the retained set, \(x_\ell(t)=|\Fix_\Omega(w\sigma)|\),
since Frobenius acts on weight values as it acts on their
weights, and distinct weights give distinct values. On a
\(W\)-orbit preserved by \(\sigma\), the average over \(w\in W\)
of the number of fixed weights in that orbit is one. Indeed,
for a given weight the fraction of \(w\)'s carrying its
\(\sigma\)-image back to it is the inverse of the orbit size.
An orbit moved by \(\sigma\) contributes zero. It follows that
\[
       \frac{1}{|W|}\sum_{w\in W}|\Fix_\Omega(w\sigma)|
         =|\Fix_{\Omega/W}(\sigma)|=r_\ell(E)
\]
by Lemma~\ref{lem:weights}. Since \(x_\ell\le d\), the
discarded points contribute \(O(q^{-1})\). This proves
\eqref{eq:local-mean}.
\end{proof}

\section{Chebotarev and the auxiliary-prime average}\label{sec:aux}

We record the uniformity needed to apply effective Chebotarev
to two families of fields. For a number field \(M\) write
\(D_M=|\disc M|\) and \(n_M=[M:\Q]\).
If \(M/k\) is Galois with group \(H\) and \(\zeta_M\) satisfies
the zero-free condition in \(\ZF(\delta)\), then, for \(x>2\),
Frei, Sofos, and Widmer \cite[Theorem~1.1]{FSW} give
\begin{equation}\label{eq:cheb}
\begin{split}
 \sum_{\substack{\Nm v\leq x\\ v\ {\rm unramified\ in}\ M/k}}
          f(\Frob_v)
   ={}& \Li(x)\,\E_H f\\
     &+O_\delta\bigl(\|f\|_\infty x^{1-\delta}
                         (\log D_M+n_M\log x)\bigr)
\end{split}
\end{equation}
for every real class function \(f\) on \(H\). The error is
uniform in \(M/k\). Indeed, the error for a conjugacy class
\(C\) in their theorem has the factor \(|C|/|H|\).
Multiplying by \(f(C)\) and summing over \(C\) gives
\eqref{eq:cheb}. This factor matters for the division fields
below, whose degrees grow with \(x\).

We use the elementary bound
\begin{equation}\label{eq:disc-general}
       \log D_M\leq n_M\sum_{p\ {\rm ramified\ in}\ M/\Q}
                                  (\log p+\log n_M).
\end{equation}
For a completion of \(M\) above \(p\), of ramification index
\(e\) and residue degree \(f\), the exponent of the local different
is at most \(e-1+e\,\operatorname{ord}_p(e)\). To see this,
pass to the maximal unramified subextension and use the derivative
of an Eisenstein polynomial for a uniformizer of the totally
ramified extension. The nonzero derivative terms at the
uniformizer have valuations distinct modulo \(e\). In particular
the leading term, of valuation \(e-1+e\,\operatorname{ord}_p(e)\),
gives an upper bound for the valuation of the derivative.
Taking norms of the local differents, summing over completions,
and using \(\sum ef=n_M\) gives \eqref{eq:disc-general}.

At a good place \(v\) let \(Q_v\) be the monic squarefree part
of \(P_v\), and let \(F_v\subseteq\overline\Q\) be its
splitting field. For any number field \(L\), put
\[
\begin{aligned}
 c_v(L)&=\#\{\text{irreducible factors of }Q_v\text{ over }L\},\\
 c(E,L)&=\#\{\text{field factors of }E\otimes_{\Q}L\}.
\end{aligned}
\]
The degree of \(F_v\) is at most \(d!\). If \(\Nm v\le X\), the
Weil bound on the eigenvalues gives
\begin{equation}\label{eq:disc-frob}
       \log|\disc Q_v|\ll_d \log X,\qquad
       \log D_{F_v}\ll_d \log X .
\end{equation}
In fact \(Q_v\) is monic and integral, and each pairwise root
difference is at most \(2\sqrt X\) in complex absolute value.
The splitting field is unramified away from the prime divisors
of \(\disc Q_v\), by separable reduction and Hensel's lemma.
Its degree is bounded, so \eqref{eq:disc-general} gives the
second estimate. The same bound, with a constant depending
also on \(L\), holds for \(F_v L^{\rm gal}\), where \(L^{\rm gal}\)
is a fixed normal closure of \(L/\Q\).

Fix \(L\), and for \(X\) large put
\begin{equation}\label{eq:scales}
        \theta=\frac{\delta}{4(d^2+1)},\qquad Y=X^\theta .
\end{equation}
Let \(\mathcal P_Y\) be the rational primes in \((Y,2Y]\)
unramified in \(E\) and \(L\), with the finitely many exceptions
to Lemmas~\ref{lem:weights} and~\ref{lem:local} removed. We enlarge this
finite exceptional set when needed. Its choice is independent of \(X\)
and \(v\). Set \(N_Y=|\mathcal P_Y|\), so \(N_Y\asymp Y/\log Y\).
For \(v\) of good reduction and \(\ell\in\mathcal P_Y\) away
from its residue characteristic put
\[
          x_{v,\ell}=x_\ell(\overline\rho_\ell(\Frob_v)).
\]
For bad \(v\), or for a summand with \(v\mid\ell\), put
\(x_{v,\ell}=0\). The two averages are
\begin{equation}\label{eq:averages}
  S_v=\frac{1}{N_Y}\sum_{\ell\in\mathcal P_Y}
                       r_\ell(L)x_{v,\ell},\qquad
  a_Y=\frac{1}{N_Y}\sum_{\ell\in\mathcal P_Y}
                       r_\ell(L)r_\ell(E).
\end{equation}

\begin{proposition}\label{prop:aux}
Assume \(\ZF(\delta)\). For all good \(v\) of norm at most \(X\),
\begin{equation}\label{eq:aux-estimate}
    S_v=c_v(L)+O_{A,K,L,\delta}\left(
         Y^{-\delta}\log Y\log X+\frac{\log X}{Y}\right).
\end{equation}
Moreover \(a_Y\to c(E,L)\).
\end{proposition}

\begin{proof}
Let \(\mathcal R_v\) be the roots of \(Q_v\) in \(\overline\Q\)
and \(\mathcal E_L=\operatorname{Hom}_{\Q}(L,\overline\Q)\).
If \(\ell\nmid\disc Q_v\) and \(v\nmid\ell\), the characteristic
polynomial of the residual representation is \(P_v\bmod\ell\).
The distinct roots of its reduction are precisely the distinct
reductions of \(\mathcal R_v\). The number lying in \(\F_\ell\)
equals the number of roots of \(Q_v\) fixed by Frobenius in
\(F_v\). Hence \(r_\ell(L)x_{v,\ell}\) is the fixed-point
character of \(\mathcal R_v\times\mathcal E_L\) evaluated at
Frobenius in \(F_vL^{\rm gal}/\Q\).

Burnside's lemma identifies the mean of this character with
the number of Galois orbits of \(\mathcal R_v\times\mathcal E_L\).
Fix an embedding \(\iota\in\mathcal E_L\). The action on
\(\mathcal E_L\) is transitive. Each product orbit meets the
fiber over \(\iota\) in one orbit of the stabilizer of \(\iota\).
This stabilizer acts on \(\mathcal R_v\) as the absolute
Galois group of \(\iota(L)\). Its orbits are exactly the
irreducible factors of \(Q_v\) over \(L\). Thus the character
mean is \(c_v(L)\). This argument also treats nonnormal \(L\).

Apply \eqref{eq:cheb} in \(F_vL^{\rm gal}/\Q\) on
\((Y,2Y]\). By \eqref{eq:disc-frob}, the degree is bounded
and its logarithmic discriminant is \(O_{d,L}(\log X)\).
The character is bounded in terms of \(d,[L:\Q]\).
The error in its sum is \(O_{d,L,\delta}(Y^{1-\delta}\log X)\).
The same estimate for the constant function replaces
\(\Li(2Y)-\Li(Y)\) by \(N_Y\) up to this error and the number
of omitted primes. At most \(O_d(\log X/\log Y)\) primes
in this interval divide \(\disc Q_v\), and at most one
lies below \(v\). The remaining omitted primes form a fixed
finite set. All these omissions together contribute
\(O_{A,K,L}(\log X/Y)\) after normalization by \(N_Y\),
for \(X\) sufficiently large. This proves
\eqref{eq:aux-estimate}.

For \(a_Y\), the character \(r_\ell(E)r_\ell(L)\) counts
fixed points on the product of the embedding sets of \(E\)
and \(L\). This product is the set of \(\Q\)-algebra maps
from \(E\otimes_{\Q}L\) to \(\overline\Q\). Each field
factor gives exactly one Galois orbit. Ordinary Chebotarev
in the fixed normal closure of \(EL\) therefore gives
\(a_Y\to c(E,L)\).
\end{proof}

\section{Concentration over places of reduction}\label{sec:concentration}

Let \(\Gamma_K=\Gal(\overline K/K)\).
Serre's independence theorem \cite[Proposition~2.11]{Zywina}
gives a finite Galois extension \(K'/K\) over which the
\(\ell\)-adic images are independent. This implies independence
of their residual images over \(K'\). Write
\[
        J_\ell=\overline\rho_\ell(\Gamma_{K'}).
\]
The algebraic monodromy group over \(K'\) is the same \(G_\ell\)
since \(G_\ell\) is connected. The integral model is also the
same because the schematic closure in the same Tate lattice
is determined by the generic fiber. Applying
\cite[Proposition~2.10]{Zywina} over \(K'\) shows that
\(J_\ell\) has uniformly bounded index in
\(\overline G_\ell(\F_\ell)\) and contains its commutator subgroup
for all sufficiently large \(\ell\).
It contains the subgroup \(I\) in Lemma~\ref{lem:local}, since the
rational points of a simply connected semisimple group over
\(\F_\ell\) are perfect for sufficiently large \(\ell\)
\cite[Sections~8 and~11]{Carter}.
We discard these additional finitely many primes in
\(\mathcal P_Y\). The use of \(K'\) concerns the images over
\(K\) and leaves the set of places being counted on \(K\).

\begin{proposition}\label{prop:second}
Assume \(\ZF(\delta)\). Then
\begin{equation}\label{eq:second-moment}
 \frac{1}{\Li(X)}\sum_{\Nm v\leq X}(S_v-a_Y)^2
 \ll_{A,K,L,\delta}
   \frac{1}{N_Y}+\frac{1}{Y^2}
       +X^{-\delta}Y^{2d^2}(\log X)^2 .
\end{equation}
\end{proposition}

\begin{proof}
Use the centered functions
\[
        f_\ell(h)=r_\ell(L)\bigl(x_\ell(h)-r_\ell(E)\bigr).
\]
They are bounded real class functions. On every coset of
\(J_\ell\) in \(\overline G_\ell(\F_\ell)\), their means are
\(O_{A,K,L}(1/\ell)\) by Lemma~\ref{lem:local}, with constants
uniform in \(\ell\). Consider distinct \(\ell,\ell'\) and let
\(H_{\ell,\ell'}\) be the joint residual image over \(K\).
By independence over \(K'\), the image of \(\Gamma_{K'}\)
in this group is \(J_\ell\times J_{\ell'}\). In particular
\(H_{\ell,\ell'}\) is a union of product cosets of this
subgroup. Each coset has the product of the uniform measures
on its two coordinates. On it the mean of \(f_\ell f_{\ell'}\)
is the product of the two coset means, so
\begin{equation}\label{eq:off-diagonal}
       \bigl|\E_{H_{\ell,\ell'}}(f_\ell f_{\ell'})\bigr|
          \ll_{A,K,L} \frac{1}{\ell\ell'} .
\end{equation}
The bound holds for each coset before averaging, so it allows
arbitrary correlations between the two coset labels over \(K\).
For \(\ell=\ell'\) the mean of \(f_\ell^2\) is bounded.

For distinct primes, \(H_{\ell,\ell'}\) is the Galois group of
\(M=K(A[\ell\ell'])\) over \(K\). The corresponding
one-prime field for a diagonal term is \(K(A[\ell])\).
For \(\ell,\ell'\in \mathcal P_Y\), the size bound
\(|\operatorname{GL}_d(\F_\ell)|\leq\ell^{d^2}\) gives
\(n_M\ll_K Y^{2d^2}\) for either field. By good reduction, the
division fields are unramified over \(K\) away from the
auxiliary primes and the fixed places of bad reduction.
The rational primes ramifying in \(M/\Q\) are therefore in a
fixed finite set together with at most \(\ell,\ell'\).
It follows from \eqref{eq:disc-general} that
\(\log D_M\ll_{A,K}Y^{2d^2}\log Y\).

After applying \eqref{eq:cheb} to each product and dividing
by \(\Li(X)\), the error for each term is
\[
          O_{A,K,L,\delta}\bigl(X^{-\delta}Y^{2d^2}(\log X)^2\bigr).
\]
The \(O_{A,K}(1)\) places of bad reduction or above the
auxiliary primes in a given term can be assigned their values
from \eqref{eq:averages} at a cost of \(O_{A,K,L}(\Li(X)^{-1})\).
Now expand \((S_v-a_Y)^2\). The \(N_Y\) diagonal terms
contribute \(O(N_Y^{-1})\), and by \eqref{eq:off-diagonal}
the off-diagonal main terms contribute \(O(Y^{-2})\).
Each error is multiplied by \(N_Y^{-2}\) and there are
\(N_Y^2\) terms. This gives \eqref{eq:second-moment}.
\end{proof}

\begin{corollary}\label{cor:count}
Under \(\ZF(\delta)\), for every fixed \(L\) one has
\[
                c_v(L)=c(E,L)
\]
at all but \(O_{A,K,L,\delta}(X^{1-\theta/2})\) good
places of norm at most \(X\), with \(\theta\) from
\eqref{eq:scales}.
\end{corollary}

\begin{proof}
By \eqref{eq:scales} the right side of \eqref{eq:second-moment}
is \(O_{A,K,L,\delta}(X^{-\theta/2})\). Indeed
\(N_Y^{-1}\ll X^{-\theta}\log X\), and
\(-\delta+2d^2\theta\le-\delta/2\).
Proposition~\ref{prop:aux} gives
\(|S_v-c_v(L)|=o(1)\) uniformly for good \(v\) with
\(\Nm v\leq X\), and \(a_Y=c(E,L)+o(1)\).
If the two integer counts differ, then
\(|S_v-a_Y|\geq 1/2\) for all sufficiently large \(X\).
Their exceptional set is therefore bounded by four times
the sum in \eqref{eq:second-moment} before normalization.
This is \(O_{A,K,L,\delta}(X^{1-\theta/2})\).
\end{proof}

\section{From factor counts to simple reduction}\label{sec:reduction}

\begin{lemma}\label{lem:separation}
Assume \(\ZF(\delta)\). Apart from
\(O_{A,K,\delta}(X^{1-\theta/2})\) good places of norm at
most \(X\), \(R_v\) is squarefree and no quotient of two
of its distinct roots is a root of unity.
\end{lemma}

\begin{proof}
Choose a positive integer \(b\) divisible by all orders
of roots of unity in fields of degree at most \(d!\).
Such an integer exists because
\([\Q(\zeta_j):\Q]=\varphi(j)\) tends to infinity with \(j\).
If \(R_v\) has a repeated root or a quotient of distinct roots
is a root of unity, the \(b\)-th powers of its roots have fewer
than \(d/m\) distinct values. In the second case the quotient
lies in \(F_v\), so its order divides \(b\).

Take any \(\ell\in\mathcal P_Y\), with \(L=\Q\) in the definition
of \(\mathcal P_Y\). At a good \(v\nmid\ell\),
the characteristic roots of \(\overline\rho_\ell(\Frob_v)\)
are reductions of the characteristic roots of \(\rho_\ell(\Frob_v)\).
This follows from integrality of the roots and reduction of
their characteristic polynomial in a splitting field.
Equalities between powered roots persist under reduction.
Thus every exceptional \(v\nmid\ell\) gives an element whose
\(b\)-th power has fewer than \(d/m\) distinct eigenvalues.
Lemma~\ref{lem:local}, applied on the cosets of \(J_\ell\),
bounds the proportion of such elements in the residual
image over \(K\) by \(O_{A,K,b}(\ell^{-1})\).
Apply \eqref{eq:cheb} for \(K(A[\ell])/K\).
The estimates on the degree and discriminant in the proof of
Proposition~\ref{prop:second} also apply here. The resulting
bound, including the places over \(\ell\), is
\[
      O_{A,K,\delta}\left(
        \frac{\Li(X)}{Y}
          +X^{1-\delta}Y^{2d^2}\log X+1\right)
       = O_{A,K,\delta}(X^{1-\theta/2}).
\]
This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The assertion at every good place is Corollary~\ref{cor:power}.
For a fixed \(L\), discard the exceptions in
Corollary~\ref{cor:count} for both \(\Q\) and \(L\) and
those in Lemma~\ref{lem:separation}. We then have \(R_v=Q_v\),
and it is irreducible over \(\Q\), since \(c(E,\Q)=1\).
This proves part~(1).

Places whose residue degree over their rational prime exceeds
one number \(O_K(X^{1/2})\), since their rational primes are
at most \(X^{1/2}\). Add them to the exceptional set.
At the remaining places \(\kappa(v)=\F_p\) for a prime \(p\).
There is no real root of \(R_v\). A real Weil \(p\)-number
would be \(\sqrt p\) or \(-\sqrt p\), and its other
\(\Q\)-conjugate would give a forbidden quotient.
By Honda--Tate over the prime field, the endomorphism algebra
of the simple isogeny type associated to a nonreal Weil
\(p\)-number is commutative \cite[Theorem~6.1]{Waterhouse}.
See also \cite[Lemma~2.1]{Zywina}. In particular the simple type
defined by a root \(\pi_v\) of \(R_v\) has characteristic
polynomial \(R_v\) itself. Denote a representative by \(B_v\).
The equality \(P_v=R_v^m\) shows that \(A_v\sim_{\F_p} B_v^m\).
For every \(j\ge1\) the roots of the characteristic polynomial
of \((B_v)_{\F_{p^j}}\) are the \(j\)-th powers of the roots of
\(R_v\). They are distinct by part~(1) and form a single
Galois orbit. That polynomial is irreducible, and
\((B_v)_{\F_{p^j}}\) is simple. Every geometric abelian
subvariety is defined over some finite extension, so \(B_v\)
is absolutely simple. Its dimension is \(g/m\).

For part~(3), put \(M_v=\Q(\pi_v)\). Specialization embeds
\(D\) into \(\End^0_{\kappa(v)}(A_v)\). The latter algebra
is \(\operatorname{Mat}_m(M_v)\) because \(A_v\sim B_v^m\)
and \(\End^0_{\kappa(v)}(B_v)=M_v\). This specialization is
defined over the residue field because the geometric
endomorphisms of \(A\) are defined over \(K\).
We claim the image of \(E\) lies in \(M_v\).
Over an algebraic closure of \(M_v\), the induced module
has dimension \(m\), and an irreducible module for
\(D\) over that closure has dimension \(m\) on each matrix
factor of the scalar extension. It follows that the module
consists of a single summand, on which \(E\) acts by
scalars. As the matrices lie over \(M_v\), these scalars
lie in \(M_v\). Thus \(E\hookrightarrow M_v\) via the
centers, after choosing \(\pi_v\). For this embedding
argument see also
\cite[Lemma~7.4.2 and Corollary~7.4.4]{CMSV} and
\cite[Proposition~3.8]{CLV}.

Using this embedding, tensor associativity gives
\begin{equation}\label{eq:tensor}
      L[t]/(R_v)\cong M_v\otimes_{\Q}L
        \cong \prod_{j=1}^{s}\bigl(M_v\otimes_E L_j\bigr).
\end{equation}
The \(E\)-algebra structure on each \(L_j\) is the one
from \(E\otimes_{\Q}L\). Every tensor product on the right
is a nonzero product of fields. Corollary~\ref{cor:count}
gives exactly \(s\) field factors on the left, so each tensor
product on the right is a field. Its \(L\)-degree is
\([M_v:E][L_j:L]\), with \([M_v:E]=2g/(m[E:\Q])\).
This proves part~(3) with the claimed exception bound.
\end{proof}

\begin{corollary}[Relative disjointness]\label{cor:disjoint}
Assume \(\ZF(\delta)\), and use the specialized embedding
\(E\hookrightarrow M_v\) in the proof of Theorem~\ref{thm:main}.
For every fixed finite extension \(L/E\), the fields \(M_v\) and
\(L\) are linearly disjoint over \(E\) at all but
\(O_{A,K,L,\delta}(X^{1-\epsilon})\) good places of norm at
most \(X\).
\end{corollary}

\begin{proof}
The given embedding \(E\hookrightarrow L\) supplies an \(L\)
factor of \(E\otimes_{\Q}L\). Equation~\eqref{eq:tensor}
and its proof say that the corresponding algebra
\(M_v\otimes_E L\) is a field at the stated places.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:mp}]
The connectedness field is a finite extension of the original
field, and over it all the algebraic monodromy groups are
connected \cite[Section~2.3]{Zywina}. Since \(D\) is a
division algebra, it is commutative exactly when \(m=1\).
Apply Theorem~\ref{thm:main} with \(L=\Q\). If \(m=1\)
the reductions in its conclusion are absolutely simple.
If \(m>1\) they split already over the residue field. The
exception estimate and the prime ideal theorem give the densities.
\end{proof}

\section{Products}\label{sec:products}

\begin{proof}[Proof of Theorem~\ref{thm:product}]
By connectedness and Faltings' theorem all geometric
endomorphisms are defined over \(K\). The idempotents of
the geometric isotypic decomposition therefore give the
decomposition up to \(K\)-isogeny stated in the theorem.
The monodromy groups of each \(A_i\) are connected, since
they are images of those of \(A\). Apply
Theorem~\ref{thm:main} to these finitely many factors
with \(L=\Q\).

It remains to check geometric nonisogeny of the resulting
simple factors. Work in the monodromy group of \(A\) at
one auxiliary prime \(\ell\). The irreducible constituents
in \(V_\ell(A_i)\) and \(V_\ell(A_j)\), for \(i\ne j\),
are nonisomorphic after scalar extension, by Faltings'
isogeny theorem and the base-change property of the
space of intertwiners. They are minuscule by Pink. The
highest-weight argument in Lemma~\ref{lem:weights} shows
that their distinct weight sets, viewed on one maximal
torus of the group of \(A\), are disjoint.
This is the weight separation underlying
\cite[Theorem~4.1]{Hui}.

At a density-one set of places of \(A\), the group generated
by the Frobenius eigenvalues is free abelian of the maximal
torus rank \cite[Proposition~2.4]{Zywina}.
At those places, evaluation on the Frobenius torus
is injective on the character lattice, as in the proof
of Lemma~\ref{lem:weights}. The eigenvalue sets of distinct
\(A_i\)'s are disjoint. A quotient of eigenvalues from
distinct factors has infinite order in the free abelian group
generated by all the eigenvalues. Hence raising the eigenvalues
to any common positive power keeps the sets disjoint. This
excludes isogeny between \(B_{i,v}\) and \(B_{j,v}\) over every
finite extension of the residue field. The isogeny giving
the product decomposition specializes away from finitely
many further places.
\end{proof}

\section*{Use of artificial intelligence}

OpenAI ChatGPT (Codex) assisted with developing and organizing
the proof, drafting and revising the text, searching the
literature, and critically checking the arguments and references.

\end{document}